\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Convergence of alternating binomial squares at prime-power cutoffs},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]
\newcommand{\A}{\mathcal A}

\newcommand{\pv}{v_p}
\newcommand{\past}{\operatorname{past}}
\newcommand{\fu}{\operatorname{fut}}
\title[Convergence of alternating binomial squares]{Convergence of alternating binomial squares at prime-power cutoffs}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 29, 2026}
\subjclass[2020]{Primary 11B65, 11S80. Secondary 11T24, 37B10}
\keywords{Alternating binomial sum, $p$-adic convergence, symbolic dynamics, Jacobi sum}
\begin{document}
\begin{abstract}
For every odd prime $p$ we classify the parameters $a$ in the $p$-adic integers for which the alternating sum of $\binom ak^2$ over $0\le k<p^r$ converges as $r$ tends to infinity. The limit is nonzero exactly at the nonnegative even integers and the negative odd integers. Infinitely many odd least residues give limit zero. All remaining parameters give infinitely many accumulation points. The main step shows that, when the valuations stay bounded, finitely many accumulation points of the successive quotients force an eventually periodic digit expansion. We prove this by localizing a Hermite interpolation formula and comparing roots with a common digit past. For a periodic tail outside the two constant endpoints we relate the multiplier over one period to Young's Jacobi sum formula.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Fix an odd prime $p$. Write $\Q_p$ for the field of $p$-adic numbers, $\pv$ for the valuation with $\pv(p)=1$, $\pv(0)=+\infty$, and $\Z_p$ for the valuation ring. We use the absolute value $|x|_p=p^{-\pv(x)}$. For $k\ge0$ and $N\ge1$ define
\[
 \binom Xk=\frac{1}{k!}\prod_{i=0}^{k-1}(X-i),\qquad
 F_N(X)=\sum_{k=0}^{N-1}(-1)^k\binom Xk^2 .
\]
An empty product is one. The binomial polynomials take values in $\Z_p$ on $\Z_p$ by density of the nonnegative integers. We fix $a\in\Z_p$ and write
\[
 a=\sum_{i\ge0}d_i p^i,\quad 0\le d_i<p,\qquad
 n_r=\sum_{i<r}d_i p^i,\qquad S_r=F_{p^r}(a)\quad(r\ge1).
\]
Thus $n_r$ is the least nonnegative residue of $a$ modulo $p^r$. Parity will always refer to an ordinary integer such as $n_r$. A cluster point of a sequence is a limit of a subsequence with indices tending to infinity.

Zhi-Hong Sun \cite[\S3]{Sun} studies alternating binomial squares at the cutoff $p$. In \cite[\S25]{Prev} we studied the passage between consecutive prime-power cutoffs. The computation there gives the nonzero-limit classification for the odd primes through $500\,000$. It uses a directed graph on digits and an additional calculation at $1093$ and $3511$. The problem at unrestricted primes is to control arbitrarily long digit patterns without hypotheses on this graph.

Young \cite[Corollary 2.3 and Theorem 3.1]{Young} gives congruences for multinomial quotients and a $p$-adic analogue of Kummer's formula. In particular his result already evaluates the limiting quotient of central binomial coefficients attached to a repeating block. We use that evaluation with explicit signs. The questions here are how to pass from the central coefficients to the original sums with an arbitrary initial block, and how to exclude all aperiodic tails when the quotients have only finitely many cluster points.

\subsection*{Main results}
For an even integer $b\ge0$ write $f_b=(-1)^{b/2}\binom b{b/2}$.
\begin{introtheorem}[Classification]\label{class}
For every odd prime $p$ and every $a\in\Z_p$ the following cases are exhaustive.
\begin{enumerate}
\item If $n_r$ is odd for infinitely many $r$, then $S_r\to0$.
\item If $a=2h$ or $a=-2h-1$ with $h\ge0$ an integer, then
\[
 \lim_{r\to\infty}S_r=
 \begin{cases}
 f_{2h},&a=2h,\\
 16^{-h}f_{2h},&a=-2h-1.
 \end{cases}
\]
\item In all other cases $S_r$ has infinitely many cluster points, all of the same finite valuation.
\end{enumerate}
\proofto{finish}
\end{introtheorem}
In particular the set giving a nonzero limit is countable. The distinction between the sums and their successive quotients is essential.

\begin{introtheorem}[Rationality from quotients]\label{quot}
Suppose $n_r$ is eventually even. Then $S_r$ is eventually nonzero with constant valuation. The sequence of units $S_{r+1}/S_r$, taken from that point on, has finitely many cluster points if and only if $a\in\Q$.
\proofto{symbolic}
\end{introtheorem}

A tail of period $s$ means $d_{i+s}=d_i$ for all $i\ge r_0$, for some $s\ge1$ and $r_0\ge1$. We call $r_0+ks$, $k\ge0$, one phase of the period. A root of unity is a number some positive integral power of which is one.

\begin{introtheorem}[Periodic tails]\label{period}
Suppose $a\in\Q\cap\Z_p$ is outside $\Z$ and $n_r$ is eventually even. Take any period $s$ of the tail and put $q=p^s$. There is an algebraic number $\beta\in\Z_p^\times$ such that
\[
 \frac{S_{r+s}}{S_r}\longrightarrow\beta .
\]
Every complex conjugate of $\beta$ has absolute value $\sqrt q$. On each phase, $S_{r_0+ks}/\beta^k$ tends to a nonzero constant. The cluster set of $S_r$ is a finite union of open balls in $\Q_p$.
\proofto{phase}
\end{introtheorem}
Section~\ref{phase} specifies the character and sign of the Jacobi sum representing $\beta$.

\begin{introcorollary}\label{dim}
For the metric $|x-y|_p$ the Hausdorff dimensions of the nonzero-limit set and the divergence set are respectively
\[
 0\qquad\text{and}\qquad\log_p\big((p+1)/2\big).
\]
The zero-limit set has full Haar measure in $\Z_p$.
\proofto{finish}
\end{introcorollary}

\section{Proof strategy and dependencies}
At an even node $n=n_r$, divide both $F_{p^r}$ and $F_{p^{r+1}}$ by $f_n$ and use $X=n+p^r Z$. To any fixed precision the resulting polynomials depend only on a bounded number of digits immediately before position $r$, once those digits are even. The value $Z=(a-n)/p^r$ encodes the digits starting at $r$. A finite list of limiting quotients therefore gives one analytic equation for the future at each fixed infinite past.

In a closed infinite family of two-sided digit sequences minimal under shift invariance, two different futures share the same past. Moving the origin backwards makes the corresponding roots arbitrarily close. Repeating the argument for successive derivatives would force an analytic function to vanish identically. A separate argument rules out a departure after an arbitrarily long periodic block. We then compute the effect of one period by the Gross--Koblitz formula \cite{GK,Robert}.

\begin{center}
\begin{tikzpicture}[node distance=6mm and 5mm,every node/.style={draw,thin,rounded corners=2pt,align=center,font=\small,text width=37mm,minimum height=10mm,inner sep=3pt},
 ex/.style={dashed,draw=citeblue},goal/.style={thick,fill=gray!10},
 arr/.style={-{Stealth[length=1.8mm]},thin}]
\node[ex] (prior) {Earlier problem \cite{Prev}\\nodal formulas};
\node[right=of prior] (val) {Lemma \ref{valuation}\\valuation criterion};
\node[right=of val,ex] (gk) {Gross--Koblitz\\\cite{GK,Robert}};
\node[below=of prior] (loc) {Lemma \ref{local}\\localization};
\node[below=of val] (prefix) {Lemma \ref{prefix}\\initial block};
\node[below=of gk] (jac) {Lemma \ref{beta}\\period multiplier};
\node[below=of loc] (dyn) {Lemma \ref{rigid}\\analytic equations};
\node[below=of prefix,goal] (ratio) {Theorem \ref{quot}\\quotients};
\node[below=of jac,goal] (period) {Theorem \ref{period}\\periodic tails};
\node[below=of ratio,goal] (main) {Theorem \ref{class}\\classification};
\node[below=of main,goal] (dim) {Corollary \ref{dim}\\dimensions};
\foreach \a/\b in {prior/val,prior/loc,loc/prefix,loc/ratio,dyn/ratio,gk/jac,prefix/period,jac/period,ratio/main,period/main,main/dim}
 \draw[arr] (\a)--(\b);
\end{tikzpicture}
\end{center}
Dashed boxes indicate antecedents or external inputs. Heavy borders indicate the main conclusions. Lemma~\ref{valuation} also supplies the valuation assertion in Theorem~\ref{quot}. We include proofs of this criterion and the nodal identities. The period calculation uses localization to remove the factor between a sum and its nodal value.

\section{Values and first derivatives at integer nodes}
Write $H_j=\sum_{i=1}^j1/i$ for $j\ge0$ and use $[x^j]$ for coefficient extraction. We record the data needed for interpolation, giving a direct derivation of the formulas used in \cite[\S25]{Prev}.

\begin{lemma}\label{nodes}
For $0\le j<N$ one has
\begin{align*}
 F_N(j)&=f_j,\quad F_N'(j)=f_j(H_j-H_{j/2}) &&(j\ {\rm even}),\\
 F_N(j)&=0,\quad F_N'(j)=\frac{-2\cdot4^{j-1}}{j f_{j-1}} &&(j\ {\rm odd}).
\end{align*}
\end{lemma}
\begin{proof}
For $k>j$ the square has a double zero at $j$. Convolution gives
\[
 F_N(j)=[x^j](1-x^2)^j,\qquad
 F_N'(j)=2(-1)^j[x^j](1-x^2)^j\log(1+x).
\]
For the second identity differentiate $(1+x)^X$ at $X=j$ and multiply by $(1-x)^j$. Its term in degree $j-k$ has sign $(-1)^{j-k}$. For $j=2t$ the even part of $\log(1+x)$ is $\tfrac12\log(1-x^2)$. Taking the derivative of $(-1)^t\binom Xt$ at $X=2t$ gives the assertion.

For $j=2t+1$ the logarithmic coefficient before multiplication by $-2$ equals
\[
 \sum_{i=0}^t\frac{(-1)^i\binom ji}{j-2i}
 =\frac12\sum_{i=0}^j\frac{(-1)^i\binom ji}{j-2i}
 =-\frac{j!}{4\prod_{i=0}^j(i-j/2)} .
\]
The first equality pairs $i$ with $j-i$. For the second use
$j!/\prod_{i=0}^j(Y+i)=\sum_{i=0}^j(-1)^i\binom ji/(Y+i)$, obtained by matching residues, at $Y=-j/2$. Pairing the factors in the denominator gives $(-1)^{t+1}((2t+1)!/(2^{2t+1}t!))^2$. Substitution yields $4^{j-1}/(jf_{j-1})$.
\end{proof}

Let $N=p^r$, $b=r-1$, $T=p^b$. For $0\le j<N$ set
\[
 E_r(j)=\sum_{i=1}^{b}\big((j\bmod p^i)\bmod 2\big),
\]
where residues are least nonnegative. At an even $j$, counting the multiples of $p^i$ in the three factorials gives
\begin{equation}\label{carry}
 \pv(f_j)=\sum_{i=1}^{b}\left(\left\lfloor j/p^i\right\rfloor
       -2\left\lfloor j/(2p^i)\right\rfloor\right)=E_r(j).
\end{equation}
Indeed the summand is the parity of $\lfloor j/p^i\rfloor$, hence that of $j\bmod p^i$. At an odd $j$ put $w=\pv(j)$. For $i\le w$ the residues of $j$ and $j-1$ are $0$ and $p^i-1$, both even. Above $w$ the two parities are complementary. Thus $E_r(j-1)=b-w-E_r(j)$. Lemma~\ref{nodes} and the bound $\pv(H_j)\ge-b$ now give
\begin{equation}\label{dval}
 \pv(F_N'(j))\ge E_r(j)-b,\qquad\text{with equality at odd }j .
\end{equation}

\subsection{Hermite interpolation}
Write $D_j=\prod_{0\le i<N,\ i\ne j}(j-i)$ and define
\[
 L_j(X)=\prod_{0\le i<N,\ i\ne j}\frac{X-i}{j-i},\quad
 c_j=L'_j(j)=\sum_{0\le i<N,\ i\ne j}\frac1{j-i}.
\]
Then $\pv(c_j)\ge-b$. All $D_j$ have the same valuation since
\begin{equation}\label{D}
 D_0/D_j=(-1)^j\binom{N-1}j=\prod_{i=1}^j(1-N/i)\in1+p\Z_p .
\end{equation}
Writing $B_j=F_N'(j)-2c_jF_N(j)$, we have
\begin{equation}\label{hermite}
 F_N(X)=\sum_{j=0}^{N-1}L_j(X)^2\big(F_N(j)+(X-j)B_j\big).
\end{equation}
The right side has degree below $2N$ and agrees with $F_N$ to order two at every node. The difference is divisible by the product of all $(X-j)^2$, of degree $2N$.

\begin{lemma}\label{valuation}
If $n=n_r$ is even then $\pv(S_r)=E_r(n)$. If $n$ is odd then
$\pv(S_r)=E_r(n)+\pv(a-n)-b$. In particular $S_r\to0$ if and only if odd residues occur infinitely often.
\end{lemma}
\begin{proof}
The case $a=n$ follows from Lemma~\ref{nodes}. Otherwise put $\delta=a-n$ and $h=\pv(\delta)\ge b+1$. The term with $j=n$ has $L_n(a)\in1+p\Z_p$. For $j\ne n$ use the exact identity
\begin{equation}\label{lag}
 L_j(n+\delta)=\frac{D_n}{D_j}\frac{\delta}{n-j}
             \prod_{\substack{0\le i<N\\i\ne n,j}}\left(1+\frac{\delta}{n-i}\right).
\end{equation}
With $t=\pv(n-j)$ this gives valuation $h-t$. The bracket in \eqref{hermite} has valuation at least $E_r(j)+t-b$ by \eqref{dval}. Since the first $t$ parities agree, $E_r(j)\ge E_r(n)-(b-t)$. The entire off-diagonal term has valuation at least
\[
 2(h-t)+E_r(j)+t-b\ge E_r(n)+2(h-b).
\]
At the central node $\delta B_n$ has valuation at least $E_r(n)+h-b$, with equality for odd $n$. This proves the formulas. Finally $E_r(n_r)$ counts the odd residues at levels $1,\ldots,r-1$. If only finitely many are odd then the valuation is eventually their total number. Otherwise it tends to infinity.
\end{proof}

\section{Localization at every precision}\label{localization}
Congruences in $Z$ will be coefficientwise. Put
\[
 R_{r,n}(Z)=F_{p^r}(n+p^{r-1}Z)/f_n\qquad(0\le n<p^r,\ n\ {\rm even}).
\]
We regard $n$ as a word of exactly $r$ digits, including leading zeros. The top digits are read from place $r-1$ downwards.

\begin{lemma}[Localization]\label{local}
Let $H\ge1$, $r\ge 2H$. If $n$ is even and its top $2H$ digits are even, then $R_{r,n}\in\Z_p[Z]$. Its reduction modulo $p^H$ depends only on those $2H$ digits, independently of $r$ and the remaining digits.
\end{lemma}
\begin{proof}
Set $P=p^{r-H}$, $Q=p^H$, so that $N=PQ$, $T=p^{r-1}=Pp^{H-1}$. Write $n=m+Pu$ with $0\le m<P$, $0\le u<Q$. The digits of $u$ are even, $m$ is even and its top $H$ digits are even. In particular
\begin{equation}\label{base}
 E_r(n)=E_r(m),\qquad E_r(m+P\ell)\ge E_r(m)\quad(0\le\ell<Q).
\end{equation}
Indeed all residues of $n$ from level $r-H$ upwards are even. We work with \eqref{hermite} at $X=n+TZ$, divided by $f_n$.

\smallskip\noindent\emph{Step 1. Discard the exterior nodes.}
If $j\not\equiv m\bmod P$, then $t=\pv(n-j)<r-H$. In \eqref{lag} the product has integral coefficients and the leading factor has valuation $b-t$. The bracket in \eqref{hermite} has coefficient valuations at least $E_r(j)+t-b$. Below level $r-H$ there are at most $r-H-1-t$ parities contributing to $E_r(n)$ beyond the first $t$. Thus the divided term has valuation at least
\[
 2(b-t)+E_r(j)+t-b-E_r(n)
 \ \ge\ b-t-(r-H-1-t)=H.
\]

\smallskip\noindent\emph{Step 2. Control the interpolation factors.}
For $j=m+P\ell$ put $V_j=F_N(j)/f_m$, $W_j=TF_N'(j)/f_m$. Both are integral by \eqref{base} and \eqref{dval}, and $V_n$ is a unit. With $L=L_j(n+TZ)$ the contribution equals
\begin{equation}\label{combine}
 \frac{1}{V_n}\left\{L^2V_j+
 L^2\left(\frac{n-j}{T}+Z\right)(W_j-2Tc_jV_j)\right\}.
\end{equation}
To see integrality even when $(n-j)/T$ has negative valuation, put
\[
 U_j=\prod_{\substack{0\le i<N\\i\ne n,j}}(1+TZ/(n-i)).
\]
For $j=n$, $L=U_n$. For $j\ne n$, formula \eqref{lag} gives
\[
 L=(D_n/D_j)\frac{TZ}{n-j}U_j,\qquad
 L^2\frac{n-j}{T}=(D_n/D_j)^2\frac{TZ^2}{n-j}U_j^2 .
\]
Here $T/(n-j)=p^{H-1}/(u-\ell)$ is integral. In $U_j$ and $Tc_j$ the exterior indices contribute factors congruent to one or summands congruent to zero modulo $p^H$, since $b-(r-H-1)=H$. At all remaining indices $i=m+Pv$ the differences divide out the common factor $P$. In \eqref{D} only multiples of $P$ can matter at this precision. The upper bounds in the two products for $D_n/D_j$ become $u,\ell$ after division by $P$. This proves the required independence for all interpolation factors in \eqref{combine}.

\smallskip\noindent\emph{Step 3. Separate the lower digits from the nodal data.}
For even $\ell$ factorial cancellation gives
\begin{equation}\label{evenlow}
 V_j=f_{\ell P}
 \frac{\prod_{i=1}^{m}(1+\ell P/i)}
      {\prod_{i=1}^{m/2}(1+\ell P/(2i))^2},
 \qquad W_j=V_jT(H_j-H_{j/2}).
\end{equation}
The sign factors multiply since both summands in $j=m+\ell P$ are even. In the harmonic sums only multiples of $P$ matter, giving $p^{H-1}(H_\ell-H_{\ell/2})$ modulo $p^H$.

For odd $\ell$ put $M=\ell P$ and $t=m/2$. Then $V_j=0$ and
\begin{equation}\label{oddlow}
 W_j=TF_N'(M)
 \frac{\prod_{i=1}^{t}(1+M/(2i-1))^2}
      {\prod_{i=1}^{2t}(1+M/i)} .
\end{equation}
Indeed, Lemma~\ref{nodes} gives the ratio $F'_N(M+2t)/(f_{2t}F'_N(M))$ as
\[
 \frac{16^t}{\binom{2t}t}
 \frac{\prod_{i=1}^t((M-1)/2+i)^2}{\prod_{i=1}^{2t}(M+i)} .
\]
Removing the constant factors using $\prod_{i=1}^t(2i-1)=(2t)!/(2^t t!)$ gives \eqref{oddlow}.

Every perturbed factor in \eqref{evenlow} and \eqref{oddlow} is a unit. Write $B=p^{r-2H}$, so $P=Bp^H$. A denominator $i$, $2i$ or $2i-1$ which is not divisible by $B$ contributes a factor congruent to one modulo $p^H$. Dividing the remaining denominators by the odd number $B$ retains their parity. They range over all, even or odd integers up to $\lfloor m/B\rfloor$, according to the product. This bound is exactly the second group of $H$ digits. The remaining numerators after division by $B$ are $\ell p^H$.

\smallskip\noindent\emph{Step 4. Stabilize the data with lower digits zero.}
For even $A\ge0$ divisible by $p^H$,
\[
 f_{pA}/f_A\equiv1\pmod {p^H}.
\]
Indeed the sign is unchanged. In the factorial ratio, removing the multiples of $p$ leaves products of units up to $pA$ and $pA/2$. Each block of length $p^H$ gives the same unit product modulo $p^H$, and there are twice as many blocks in the numerator. Thus $f_{\ell P}$ for even $\ell$ is stable as $P$ is multiplied by $p$.

For odd $A$ divisible by $p^H$ one has the exact formula
\[
 f_{A-1}=\prod_{i=1}^{(A-1)/2}(1-A/i).
\]
On replacing $A$ by $pA$ the multiples of $p$ give the old product, and the other factors are one modulo $p^H$. In particular the \emph{ratio} $f_{pA-1}/f_{A-1}$ is one modulo $p^H$, even if the products have positive valuation. Now
\[
 TF_N'(M)=-\frac{2p^{H-1}4^{M-1}}{\ell f_{M-1}} .
\]
This number is integral by \eqref{dval} at $M$. When $P$ is multiplied by $p$, the power of $4$ changes by a factor $4^{(p-1)M}\equiv1\bmod p^H$, since $4^{p-1}\in1+p\Z_p$ and $p^H\mid M$. The ratio just proved handles the denominator. This stabilizes the odd data and completes the proof of the lemma.
\end{proof}

\subsection{The two polynomials at a cut}
For an even node $n<p^r$ put
\[
 A_{r,n}(Z)=R_{r,n}(pZ),\qquad
 B_{r,n}(Z)=R_{r+1,n}(Z).
\]
In the latter expression the word for $n$ has an additional top zero. If $n=n_r$ is eventually even, then $d_r$ is eventually even by $n_{r+1}-n_r=p^rd_r$. For every fixed $H$ the hypotheses of Lemma~\ref{local} therefore hold for both polynomials at all large $r$. For $H=1$ we obtain
\begin{equation}\label{AB}
 A_{r,n}(Z)\equiv1\pmod p,\qquad B_{r,n}(0)=1,\qquad B_{r,n}(1)=0 .
\end{equation}
The last equality follows because $n+p^r$ is an odd node below $p^{r+1}$. These two evaluations suffice for nonconstancy.

Let $\A=\{0,2,\ldots,p-1\}$. A past is a sequence $w=(\ldots,w_{-2},w_{-1})$ in $\A$. Its truncation to $r$ places represents the integer $m_r(w)=\sum_{j=1}^rw_{-j}p^{r-j}$. A restricted series is a series $G=\sum_{k\ge0}g_kZ^k$ with $g_k\in\Z_p$ and $g_k\to0$. Denote the ring of these series by $\Z_p\langle Z\rangle$, with norm $\|G\|=\sup_k|g_k|_p$. It is complete since a uniform limit of coefficient sequences tending to zero still tends to zero. By Lemma~\ref{local} the limits
\begin{equation}\label{limits}
 A_w=\lim_{r\to\infty} A_{r,m_r(w)},\qquad
 B_w=\lim_{r\to\infty} B_{r,m_r(w)}
\end{equation}
exist in this norm. Pasts agreeing in their last $2H$ places give the same reductions modulo $p^H$. Thus both functions of $w$ are continuous for the topology of agreement on finite blocks. The same limits hold along any increasing sequence of cut positions for which the top digits stabilize to $w$, provided the nodes are even. This last assertion allows arbitrary digits in the distant past. Formula \eqref{AB} passes to the limit.

\section{Analytic equations for digit sequences}\label{symbolic}
Consider two-sided words $x=(x_i)_{i\in\Z}\in\A^\Z$. Write
\[
 (\sigma x)_i=x_{i+1},\qquad \past(x)=(x_i)_{i<0},\qquad
 \fu(x)=\sum_{i\ge0}x_i p^i .
\]
The topology is agreement on every fixed finite block as the words approach a limit. The space is compact by diagonal extraction, and $\sigma$ is a homeomorphism. A subshift is a nonempty closed set invariant under $\sigma$ and $\sigma^{-1}$. A subshift is minimal if it contains no smaller subshift.

\begin{lemma}[Analytic constraint]\label{rigid}
Let $G_w\in\Z_p\langle Z\rangle$ depend continuously in norm on the past $w$. Assume $G_w$ is a nonzero series for every $w$. Suppose that on a subshift $X$,
\begin{equation}\label{constraint}
 G_{\past(x)}(\fu(x))=0\qquad(x\in X).
\end{equation}
Every minimal subshift of $X$ is a finite periodic orbit. Moreover no $x\in X$ can agree with a periodic word at every negative index and differ at index zero.
\end{lemma}
\begin{proof}
Translation by any element $z\in\Z_p$ takes restricted series to restricted series. Indeed this substitution has norm at most one on polynomials by the binomial theorem and therefore extends by completion. The inverse is translation by $-z$. Differentiation also has norm at most one. Evaluation varies continuously in the series and in the point, since a polynomial with integral coefficients is $1$-Lipschitz on $\Z_p$ and the convergence of partial sums is uniform.

\smallskip\noindent\emph{Step 1. Two futures for one past.}
Suppose a minimal subshift $Y\subseteq X$ is infinite. There exist $x,y\in Y$ with the same past and $x_0\ne y_0$. Indeed, if there were no such pair, some length $l\ge1$ of past would already determine the next digit. Otherwise pairs agreeing on the last $l$ indices and differing at zero would have a convergent subsequence of pairs giving the forbidden coincidence. Each occurring block of length $l$ would then have a unique successor block. The successor map on this finite set is onto by the existence of predecessors in two-sided words. It is a permutation, making every word periodic with only finitely many possibilities. This contradicts infinitude.

\smallskip\noindent\emph{Step 2. Raise the order of vanishing.}
We prove inductively that \eqref{constraint} holds on $Y$ with $G$ replaced by its $j$th ordinary derivative for every $j\ge0$. The case $j=0$ is given. For $h\ge1$ the two words $\sigma^{-h}x,\sigma^{-h}y$ still have the same past, say $w_h$. Their future values $u_h,v_h$ satisfy $\pv(u_h-v_h)=h$, since the first different digit occurs at index $h$. By induction the same series $G_{w_h}^{(j)}$ vanishes at both values. Translate to $u_h$, subtract the two evaluations and divide by $v_h-u_h$. All terms beyond the linear term are multiples of $p^h$ after this division. Hence
\[
 G_{w_h}^{(j+1)}(u_h)\in p^h\Z_p.
\]
Every point of $Y$ is a subsequential limit of $\sigma^{-h}x$ as $h\to\infty$. The set of such limits is nonempty, closed and invariant in both directions, hence equals $Y$ by minimality. Continuity proves the induction step. All Taylor coefficients at each of these points now vanish because the field has characteristic zero. Invertibility of translation contradicts $G_w\ne0$. A finite minimal subshift is a single cycle.

\smallskip\noindent\emph{Step 3. Exclude a departure from a periodic past.}
Suppose $x$ agreed before zero with a periodic word $y$ of period $s$ and $x_0\ne y_0$. For every $k\ge1$ the past of $\sigma^{-ks}x$ equals $\past(y)$. Its future value is
\[
 \fu(y)+p^{ks}\big(\fu(x)-\fu(y)\big).
\]
These are distinct roots of a single series $G_{\past(y)}$ tending to $\fu(y)$. A nonzero restricted series cannot have such roots. After translation to the limit, factor out the lowest nonzero power of $Z$. The remaining series has nonzero constant term, which dominates all higher terms sufficiently near zero. This contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quot}]
Lemma~\ref{valuation} gives the valuation assertion. Replace the finitely many odd digits by zeros in the symbolic word only, and extend the word to negative indices by zeros. Denote the resulting two-sided word by $d$. Let $X$ consist of all limits of $\sigma^r d$ along $r\to\infty$. This is a subshift. At the original parameter put $z_r=(a-n_r)/p^r$. At all sufficiently late cuts we have
\[
 \frac{S_{r+1}}{S_r}=
 \frac{B_{r,n_r}(z_r)}{A_{r,n_r}(z_r)}.
\]
Along any subsequence with $\sigma^r d\to x$ one has $z_r\to\fu(x)$. By \eqref{limits} the quotient tends to $B_w(\fu(x))/A_w(\fu(x))$, with $w=\past(x)$ and unit denominator. All cluster points arise this way by subsequence extraction.

If the set $E$ of these quotient limits is finite, put
\[
 G_w(Z)=\prod_{\lambda\in E}\big(B_w(Z)-\lambda A_w(Z)\big).
\]
This is a norm-continuous family and satisfies \eqref{constraint}. In fact $G_w(1)$ is a unit by \eqref{AB} and $\lambda\in\Z_p^\times$. A minimal subshift of $X$ exists by compactness and the nested intersection property for chains of nonempty closed invariant subsets. By Lemma~\ref{rigid} it contains a periodic word $y$ of period $s$.

There are arbitrarily late blocks of $d$ agreeing with $y$ for arbitrarily many consecutive places. If $d$ were not eventually periodic, after each such block there would be a first disagreement with the same periodic continuation. Shift the origin to this disagreement. Choose a subsequence along which the matching lengths tend to infinity and the phase modulo $s$ is fixed. A further subsequence converges to an element of $X$ with a periodic past and a different digit at zero, contrary to Lemma~\ref{rigid}. Thus the tail is periodic. Conversely, for an eventually periodic tail $X$ is finite and so is the set of quotient limits.

Finally a periodic tail sums to a rational number by the geometric series. Conversely for $a=A/B\in\Z_p$ with $A,B$ integers, $B>0$ and $p\nmid B$, the numbers $(A-Bn_r)/p^r$ are integers of ordinary absolute value at most $|A|+B$. The next digit is determined by dividing this integer by $B$ modulo $p$. Subtracting $B d_r$ and dividing by $p$ gives the next integer. This deterministic evolution on a finite set is eventually periodic.
\end{proof}

\section{The effect of a full period}\label{phase}
Suppose $a\in\Q\cap\Z_p$ is outside $\Z$ and $n_r$ is eventually even. Choose a cut $r_0$ in the periodic tail so late that $n_{r_0}$ is even and all subsequent digits are even. Let $s\ge1$ be a period and write
\[
 q=p^s,\qquad 2A=\sum_{i=0}^{s-1}d_{r_0+i}p^i,\qquad
 m_k=A\frac{q^k-1}{q-1}\quad(k\ge0).
\]
Here $0<2A<q-1$, since the two endpoints would give ordinary integers. Each base-$p$ digit of $A$ lies in $[0,(p-1)/2]$. Multiplication by two in $m_k$ produces no carries.

\subsection{Removing a fixed initial block}
\begin{lemma}\label{prefix}
On the phase $r=r_0+ks$ the quotient $S_r/f_{2m_k}$ tends to a nonzero element of $\Q_p$.
\end{lemma}
\begin{proof}
On this phase $z_r=(a-n_r)/p^r$ is constant and the top digits of $n_r$ stabilize on every fixed block. Consequently $S_r/f_{n_r}=A_{r,n_r}(z_r)$ tends to a unit by \eqref{limits} and \eqref{AB}. Put $n_*=n_{r_0}$, $P_*=p^{r_0}$. We have $n_r=n_*+2P_*m_k$. The factorial calculation of \eqref{evenlow} gives
\[
 \frac{f_{n_r}}{f_{2m_k}}=
 f_{n_*}\frac{f_{2P_*m_k}}{f_{2m_k}}
 \frac{\prod_{i=1}^{n_*}(1+2P_*m_k/i)}
      {\prod_{i=1}^{n_*/2}(1+P_*m_k/i)^2}.
\]
The last quotient tends to a unit since $m_k\to-A/(q-1)$ in $\Z_p$ and $i<P_*$. For $t\ge0$ put $U(t)=\prod_{1\le j\le t,\ p\nmid j}j$. Removing multiples of $p$ from the factorials gives
\[
 \frac{f_{2pt}}{f_{2t}}=\frac{U(2pt)}{U(pt)^2}.
\]
This is a continuous unit function of the nonnegative integer $t$ in the following uniform sense. If $t'\ge t$ and $p^H\mid t'-t$, each additional block of length $p^H$ contributes the same unit product modulo $p^H$, and the number of new blocks in the numerator is twice that in each denominator factor. The ratios thus agree modulo $p^H$. Taking the product for $t=p^j m_k$, $0\le j<r_0$, proves convergence to a unit for the middle quotient. The remaining factor $f_{n_*}$ is nonzero.
\end{proof}

\subsection{Gamma factors and characters}
We use Morita's function $\Gamma_p$, defined on the positive integers by
\[
 \Gamma_p(n)=(-1)^nU(n-1)
\]
and extended continuously to $\Z_p$. To see that the extension exists, a block of length $p^H$ in $U$ contributes $-1\bmod p^H$ for $H\ge1$. Pairing units with their inverses leaves only $\pm1$, since $p$ is odd. The sign $(-1)^{p^H}$ cancels this factor. Thus arguments congruent modulo $p^H$ give congruent values. We will use
\begin{equation}\label{reflection}
 \Gamma_p(z)\Gamma_p(1-z)=(-1)^{a_0(z)},\qquad 1\le a_0(z)\le p,\quad a_0(z)\equiv z\bmod p .
\end{equation}
Indeed $\Gamma_p(z+1)/\Gamma_p(z)$ is $-z$ at units and $-1$ at multiples of $p$ by the definition and continuity. Hence $\Gamma_p(1)=-1$, $\Gamma_p(0)=1$. Increasing $z$ by one changes the sign of the product in \eqref{reflection} exactly when $z$ is a unit. The right side obeys the same rule, so induction and density give the identity.

Write $\F_q$ for the finite field of order $q$ and $\omega$ for its Teichm\"uller character. We identify $\F_q$ with the corresponding subfield of the residue field of an algebraic closure of $\Q_p$. For $t\ne0$, $\omega(t)$ is the unique $(q-1)$st root of unity reducing to $t$ by simple root lifting. Extend all nontrivial multiplicative characters by zero at zero. Define the Jacobi sum
\[
 J(\chi,\chi)=\sum_{t\in\F_q}\chi(t)\chi(1-t).
\]
Write $\{y\}=y-\lfloor y\rfloor$ for a rational fractional part, and $\tau(b)$ for the sum of the base-$p$ digits of a nonnegative integer $b$.

Put $\chi=\omega^{-A}$. Young's congruence \cite[Corollary 2.3]{Young} with two equal indices $A,A$ gives the unsigned binomial quotient below. His definition \cite[(2.7)]{Young} includes a leading minus sign in the Jacobi sum. Thus the limit of the unsigned quotient is $-J(\chi,\chi)$ in our convention. We spell out the specialization via Gross--Koblitz to verify all signs and the action of a phase change.

\begin{lemma}\label{beta}
For $\chi=\omega^{-A}$ we have
\begin{equation}\label{betaid}
 \lim_{k\to\infty}\frac{f_{2m_{k+1}}}{f_{2m_k}}
 =\beta,\qquad \beta=(-1)^{A+1}J(\chi,\chi).
\end{equation}
The value is independent of the phase. It is a unit in $\Z_p$ and has absolute value $\sqrt q$ in every complex embedding.
\end{lemma}
\begin{proof}
\emph{Step 1. Strip exactly one period.}
Set $b_i=\lfloor m_{k+1}/p^i\rfloor$ for $0\le i\le s$. Since all digits are at most $(p-1)/2$, the lower $i$ digits represent at most $(p^i-1)/2$. Hence $\lfloor2m_{k+1}/p^i\rfloor=2b_i$. In particular $b_s=m_k$ and the powers of $p$ from the multiples of $p$ cancel at each step. As $m_{k+1}=q m_k+A$, the sign changes by $(-1)^A$. Therefore
\begin{align}
 \frac{f_{2m_{k+1}}}{f_{2m_k}}
 &=(-1)^A\prod_{i=0}^{s-1}\frac{U(2b_i)}{U(b_i)^2}\notag\\
 &=(-1)^A\prod_{i=0}^{s-1}
       \frac{-\Gamma_p(1+2b_i)}{\Gamma_p(1+b_i)^2}.\label{strip}
\end{align}

\smallskip\noindent\emph{Step 2. Identify the limiting arguments and signs.}
For $i<s$ let $\rho_i=A\bmod p^i$ and
\[
 C_i=\lfloor A/p^i\rfloor+p^{s-i}\rho_i,\qquad x_i=C_i/(q-1).
\]
The integers $C_i$ are cyclic rotations of the digits of $A$, with $0<2C_i<q-1$. Indeed doubling the rotated digits gives the same rotation of $2A$ without carries, so neither endpoint is possible. Since $m_{k+1}\equiv \rho_i\bmod p^i$ and $m_{k+1}\to-A/(q-1)$,
\[
 b_i=\frac{m_{k+1}-\rho_i}{p^i}
 \longrightarrow-\frac{A+(q-1)\rho_i}{p^i(q-1)}=-x_i .
\]
Each $2C_i$ has an even units digit $e_i$ between $0$ and $p-1$. Since $q-1\equiv-1\bmod p$, we obtain $a_0(2x_i)=p-e_i$ is odd, including when $e_i=0$. Here $a_0(\cdot)$ denotes the positive residue in \eqref{reflection}. By that formula,
\[
 \frac{-\Gamma_p(1-2x_i)}{\Gamma_p(1-x_i)^2}
 =\frac{\Gamma_p(x_i)^2}{\Gamma_p(2x_i)}.
\]
It follows that the limit in \eqref{strip} is $(-1)^A\prod_{i=0}^{s-1}\Gamma_p(x_i)^2/\Gamma_p(2x_i)$, a $p$-adic unit.

\smallskip\noindent\emph{Step 3. Apply Gross--Koblitz.}
For clarity, let $\zeta$ be a primitive $p$th root of unity, $\operatorname{Tr}$ the field trace from $\F_q$ to $\F_p$, and $\psi(t)=\zeta^{\operatorname{Tr}(t)}$. This additive character is nontrivial. Indeed $\operatorname{Tr}(t)=\sum_{i=0}^{s-1} t^{p^i}$ is a nonzero polynomial of degree $p^{s-1}<q$. Hence as an $\F_p$-linear map into $\F_p$ the trace is onto. For a nontrivial multiplicative character $\rho$ use the Gauss sum $g(\rho)=\sum_{t\in\F_q}\rho(t)\psi(t)$. In this convention the Gross--Koblitz formula \cite{GK}, \cite[Theorem 4]{Robert} is
\[
 g(\omega^{-c})=-\pi^{\tau(c)}
 \prod_{j=0}^{s-1}\Gamma_p\left(\left\{\frac{p^j c}{q-1}\right\}\right)
 \qquad(0<c<q-1),
\]
where $\pi^{p-1}=-p$ and $\pi\equiv\zeta-1\bmod\pi^2$. In the product $g(\chi)^2$ group the terms indexed by $t,u$ according to $v=t+u$. The group $v=0$ contributes zero because $\chi^2$ is nontrivial. For $v\ne0$ write $t=vy$, $u=v(1-y)$. This gives $g(\chi)^2=g(\chi^2)J(\chi,\chi)$. Since $\tau(2A)=2\tau(A)$, the powers of $\pi$ cancel. The fractions for $c=A$ run over the $x_i$ with multiplicity, because $C_i\equiv p^{s-i}A\bmod(q-1)$. Those for $c=2A$ are $2x_i$. Thus
\[
 J(\chi,\chi)=-\prod_{i=0}^{s-1}\frac{\Gamma_p(x_i)^2}{\Gamma_p(2x_i)},
\]
which proves \eqref{betaid}. Rotating the phase permutes the factors and preserves the parity of $A$, which equals the parity of its digit sum.

\smallskip\noindent\emph{Step 4. Compute the archimedean size.}
In every complex embedding the character values at nonzero arguments have modulus one. For a nontrivial character $\rho$, changing variables $t=uy$ in the absolute square gives
\[
 |g(\rho)|^2=\sum_{y\ne0}\rho(y)\sum_{u\ne0}\psi(u(y-1))=q.
\]
Indeed the inner sum is $q-1$ for $y=1$ and $-1$ otherwise by additive orthogonality, and $\sum_{y\ne0}\rho(y)=0$. The same argument applies to every conjugate because the characters remain nontrivial. The quotient $g(\chi)^2/g(\chi^2)$ therefore has modulus $\sqrt q$ in each embedding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{period}]
Lemmas~\ref{prefix} and \ref{beta} give the claimed ratio on every phase, with the same $\beta$. Let $V_k=S_{r_0+ks}$ on one phase. Eventually $V_k\ne0$ and $V_{k+1}/(\beta V_k)\to1$. In $\Q_p$ a product of such unit factors converges to a unit. Indeed for every $H$ every sufficiently late finite product belongs to $1+p^H\Z_p$. Consequently $V_k/\beta^k\to c\ne0$.

It remains to describe the cluster set of the powers of $\beta$. Let $t$ be the order of $\beta\bmod p$ in $\F_p^\times$. Since $\sqrt q>1$, Lemma~\ref{beta} rules out a root of unity. Thus $e=\pv(\beta^t-1)$ is finite and at least one. The binomial theorem gives
\[
 \pv\big((\beta^t)^{p^j}-1\big)=e+j\qquad(j\ge0).
\]
Indeed raising $1+u$ with $\pv(u)\ge1$ to the $p$th power gives $pu$ as the unique term of lowest valuation after subtraction of one, since $p$ is odd. It follows that the powers of $\beta^t$ run through all $p^j$ residues of $1+p^e\Z_p$ modulo $p^{e+j}$, each infinitely often. Hence the phase has cluster set
\[
 \bigcup_{i=0}^{t-1}c\beta^i(1+p^e\Z_p).
\]
Each set in this union is an open ball, and there are only finitely many phases.
\end{proof}

\section{Classification and metric consequences}\label{finish}
\begin{proof}[Proof of Theorem~\ref{class}]
The zero case follows from Lemma~\ref{valuation}. In the eventually even case the sums stay on one sphere of nonzero radius. If their cluster set were finite, every cluster point of the quotients would be a ratio of two members of that set, by compactness applied to pairs $(S_r,S_{r+1})$. Theorem~\ref{quot} forces rationality. For a rational parameter outside $\Z$, Theorem~\ref{period} gives infinitely many cluster points, a contradiction.

For a nonnegative integer the residue eventually equals the integer, so only an even integer can occur in this case. Lemma~\ref{nodes} gives its value. For a negative integer $a=-d-1$ with $d\ge0$ the residue is eventually $p^r-d-1$, even exactly when $d$ is even. We evaluate the limit directly. For odd $N$ let $B=(1-x)(1-y)$. The identity $\binom{-d-1}k=(-1)^k\binom{d+k}d$ and the geometric sum give
\[
 F_N(-d-1)=[x^dy^d]\sum_{k=0}^{N-1}(-1)^k B^{-k-1}
 =[x^dy^d]\frac{1+B^{-N}}{1+B}.
\]
Each fixed coefficient of $B^{-N}$ is polynomial in $N$ over $\Q$ by the binomial theorem. Letting $N=p^r\to0$ in $\Q_p$, the limit is
\[
 [x^dy^d]\frac{2}{1+B}=2[x^d]\frac{(1-x)^d}{(2-x)^{d+1}}
 =4^{-d}[w^d](1-w^2)^d .
\]
For the last equality take the coefficient of $x^{-1}dx$ after multiplying by $x^{-d-1}$ and substitute $x=2w/(1+w)$, $dx=2\,dw/(1+w)^2$. This substitution preserves the residue since each monomial differential other than $dx/x$ has a Laurent primitive, and $dx/x=dw/w-dw/(1+w)$. For $d=2h$ the result is $16^{-h}f_{2h}$. This exhausts the cases.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{dim}]
Recall that Hausdorff dimension is the threshold exponent for coverings by sets of arbitrarily small diameter, with cost the sum of their diameters raised to that exponent. A countable set has dimension zero, and a countable union has dimension the supremum of the individual dimensions by countable subadditivity of Hausdorff measure. Put $D=(p+1)/2$. All words using the $D$ even digits have even residues at every level. Conversely eventual evenness of the residues forces an even digit tail. Thus the set with bounded eventual valuations lies between the even digit set and a countable union of translated and scaled copies of it.

At depth $j$ the even digit set has $D^j$ cylinders of diameter $p^{-j}$, giving the upper bound $\log_pD$. Give each cylinder mass $D^{-j}$ using independent uniform digits. A set of diameter $p^{-j}$ lies in one ball of that diameter and has outer mass at most $D^{-j}$. Singletons have mass zero. Every cover thus has cost at least one at exponent $\log_p D$, giving the reverse inequality. Removing the countable set in Theorem~\ref{class} leaves this positive dimension unchanged. The Haar probability of an all-even tail starting at a fixed position is $\lim_{j\to\infty}(D/p)^j=0$. Taking the countable union proves the measure assertion.
\end{proof}

\section{Examples and scope}
At $p=3$ take $a=-1/4$. Its digits are $2,0,2,0,\ldots$ since $2/(1-9)=-1/4$. Every residue is even, and for $s=2$ the associated character has $A=1$. The multiplier $\beta$ is $286\bmod 729$ by direct finite-field lifting as described below. In particular $\beta\equiv1\bmod3$ and $\pv(\beta-1)=1$. The digits of $n_r$ consist of zeros and twos, so the digits of $n_r/2$ are zeros and ones. In characteristic three, $(1+x)^{n_r}=\prod_{i<r}(1+x^{3^i})^{d_i}$, hence $\binom{n_r}{n_r/2}\equiv2^j$ with $j$ the number of twos. The sign is $(-1)^j$. Thus $S_r\equiv1\bmod3$ eventually by \eqref{AB}, and $S_{r_0+2k}/\beta^k\equiv1\bmod3$ on each phase for large $k$. Therefore the cluster set is the entire ball $1+3\Z_3$.

For a different behavior, $a=\sum_{k\ge1}2p^{k!}$ has even digits at every odd prime and has arbitrarily long gaps between successive nonzero digits. Its expansion is not eventually periodic. Its quotients have infinitely many cluster points by Theorem~\ref{quot}. The classification does not determine the topology of the cluster set of the sums at every irrational parameter. The odd prime hypothesis is used already in the nodal valuation law and in the digit parities.

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N11/code}.

\begingroup\small
The arguments are independent of the computations. Running \texttt{python3 verify.py} with assertions enabled uses only the standard library. It checks the valuation formula at $1\,935$ integer inputs by a direct binomial recurrence. It compares $109$ pairs of entire normalized polynomials modulo $p^H$ at $1\le H\le3$, allowing initial blocks with odd digits. For the latter test, clear the powers of $p$ from each numerator factor $n-i+p^{r-1}Z$ and the factorial denominator, keeping the net power separately. The net power is nonnegative since every consecutive block of $p^j$ indices contains one representative of $n$ modulo $p^j$ for $1\le j<r$. At most $p$ numerator factors have a unit slope after clearing. Thus degrees at least $2p+H+\pv(f_n)$ in the square vanish at the working precision before division by $f_n$.

For $69$ admissible blocks of length one or two the script compares the stripped factorial product with a direct Jacobi sum. In degree two it chooses a nonsquare $d\bmod p$ and computes with $w^2=d$ modulo $p^H$. To lift a nonzero residue, raise any lift to $q^H$. Its quotient by the Teichm\"uller representative belongs to $1+p\Z_p[w]$, so this exponent kills that quotient modulo $p^H$ by the binomial theorem. The representative itself is fixed by the $q$th power. The factorial calculation in \eqref{strip} uses $k=\lceil H/s\rceil$, which suffices because $b_i+x_i=Aq^{k+1}/(p^i(q-1))$ is divisible by $p^H$ for $i<s$. Selected residues are given below.
\[
\begin{array}{rrrrr}
\toprule
p&s&A&p^H&\beta\bmod p^H\\\midrule
5&1&1&3125&988\\
3&2&1&729&286\\
5&2&1&3125&2823\\
7&2&9&2401&2025\\\bottomrule
\end{array}
\]

\endgroup
\section*{Provenance statement}
This manuscript builds on the authors' work on prime-power truncations. OpenAI's ChatGPT and Codex assisted with the derivations, literature searches, drafting, verification code and typesetting. The computations are finite checks. No formal verification or independent human review of this version is claimed.

\end{document}